\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\ML}{M^{L}}
\title{The Exact Value of $\ML(7)$ for Local Identifying Codes in the 7-Cube}
\author{Travis Scheidl}
\date{13 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the minimum size $\ML(7)$ of a local identifying code in the
binary 7-cube $Q_7$. An explicit code with 24 words shows $\ML(7)\le24$.
For the lower bound, existence of a code with at most 23 words is encoded
in CNF, split into 19 symmetry-reduced cases, and each case is refuted by
CaDiCaL with a DRAT proof verified by an independent checker
(\texttt{drup\_check} or the standard \texttt{drat-trim}). Hence
$\ML(7)=24$. Code, CNFs, proofs, logs, and a SHA-256 manifest accompany
this note in a supplementary package (Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25163790}{10.5281/zenodo.25163790}).
\end{abstract}
\section{Introduction}
Herva, Laihonen and Lehtil\"a introduced local identifying codes in binary
hypercubes \cite{HLL}. For $C\subseteq V(G)$ write $I_C(u)=N[u]\cap C$.
A \emph{local identifying code} covers every vertex and satisfies
$I_C(u)\ne I_C(v)$ for every adjacent pair $u,v$; non-adjacent vertices
need not be separated. Let $\ML(n)$ be the minimum size in $Q_n$.
Known values include $\ML(6)=14$ \cite{Scheidl6}; Table 1 of \cite{HLL}
lists $21\le\ML(7)\le28$, the best bounds found in literature sweeps on
13 December 2026. We make no priority claim beyond the dated sweep record
in the supplementary package.
\begin{theorem}$\ML(7)=24$.\end{theorem}
\section{Encoding}
Let $x_v\in\{0,1\}$ indicate $v\in C$. Covering is
$\sum_{v\in N[u]}x_v\ge1$ for every $u$. For an edge $uv$,
$I_C(u)\ne I_C(v)$ iff $C\cap(N[u]\triangle N[v])\ne\varnothing$, so
separation is $\sum_{w\in N[u]\triangle N[v]}x_w\ge1$ for every edge.
For $n=7$: 128 variables, 128 covering clauses of size 8, and 448
separation clauses of size 12. The bound $\sum x_v\le23$ is encoded with
the totalizer cardinality encoding (PySAT \texttt{CardEnc}) \cite{Bailleux,PySAT},
giving case CNFs of 1,024 variables and about 9,615 clauses.
\section{Symmetry reduction and cases}
Translation $C\mapsto C\oplus c$ ($c\in C$) gives a code containing $0$,
so $x_0=1$ is without loss of generality. Coordinate permutations fix $0$
and permute its neighbours $e_0,\dots,e_6$, so
$x_{e_0}\ge\cdots\ge x_{e_6}$ is WLOG. Covering $1111111$ forces a nonzero
codeword; let $w$ be the minimum weight of one. Permuting coordinates
sends such a codeword to the first $w$ bits, and all vertices of weight
$1,\dots,w-1$ are forbidden. This gives exhaustive cases $w=1,\dots,7$.
For $w=1$, let $t=|C\cap\{e_0,\dots,e_6\}|\ge1$; ordering gives cases
$t=1,\dots,7$ (first $t$ neighbours in, rest out). The case $t=1$ is split
further by $a$, the number of weight-2 codewords containing bit 0; the
stabilizer permutes coordinates $1,\dots,6$, so $a=0,\dots,6$ with the
first $a$ such words in and the rest out is exhaustive. The certificate
therefore has 19 cases: $w=3,\dots,7$; $w=2$; $w=1,t=2,\dots,7$; and
$w=1,t=1,a=0,\dots,6$. (The unsplit $t=1$ proof was truncated and is
superseded by the $a$-subcases; it is not part of the certificate.)
\section{Computation and certificate}
\paragraph{Upper bound.} The following 24 words, verified directly from
the definition (covering 128/128, adjacent separation 448/448), form a
local identifying code in $Q_7$:
\begin{center}\small\texttt{
0001010 0001101 0010011 0010100 0011100 0011101\\
0100000 0100001 0110011 0110111 0111011 0111100\\
1000110 1000111 1001000 1001010 1011010 1011101\\
1100001 1100110 1101110 1101111 1110000 1110001}
\end{center}
Hence $\ML(7)\le24$. A mixed-integer program (HiGHS) independently found
optimum 24 with zero gap; this is corroboration, not the certificate.
\paragraph{Lower bound.} Each of the 19 case CNFs was refuted by CaDiCaL
1.9.5 (via PySAT) with DRAT proof logging. Every proof was verified:
$w=3,\dots,7$ and $w=1,t=5,6,7$ and $t=2,3,4$ by the standalone RUP checker
\texttt{drup\_check} (\texttt{s VERIFIED}); $w=2$ and the seven
$t=1,a$ subcases by standard \texttt{drat-trim} (\texttt{s VERIFIED},
0 RAT lemmas; a truncated-proof negative control was correctly rejected).
Solver times ranged from instant ($w\ge3$) to 449 s ($t=1,a=1$); the
hardest checks took 872 s ($w=2$) and 714 s ($t=1,a=1$). Together with the
exhaustiveness argument, no code of size at most 23 exists, so
$\ML(7)\ge24$ and $\ML(7)=24$.
\section{Disclosure and reproducibility}
This work was directed, scoped, and supervised by the human contributor,
who takes responsibility for the submission. Draft text, computation, and
code were primarily AI-generated under that direction; no AI system is a
contributor or author. The supplementary package contains generating and
verifying scripts, the explicit code, all 19 case CNFs, gzipped DRAT
proofs, solver/checker logs, the literature sweep record, and a SHA-256
manifest (\texttt{sha256sum -c SHA256SUMS}); it is deposited at Zenodo
under DOI
\href{https://doi.org/10.5281/zenodo.25163790}{10.5281/zenodo.25163790}.
\end{document}